\documentclass[10pt,letterpaper]{amsart}
\usepackage[letterpaper,left=1in,right=1in,top=0.80in,bottom=0.80in]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{booktabs,longtable,array}
\usepackage[hidelinks]{hyperref}
\newtheorem{lemma}{Lemma}
\newtheorem{proposition}{Proposition}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newcommand{\CW}{\operatorname{CW}}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathcal R}
\title[Residue-class energy-parity bound]{A Residue-Class Energy-Parity Bound for the Nonexistence of Circulant Weighing Matrices}
\author{Maxim Antakov}
\address{Independent Researcher, Kitchener, Ontario, Canada}
\email{maxim.antakov@gmail.com}
\date{}
\subjclass[2020]{Primary 05B20; Secondary 05B10.}
\keywords{Circulant weighing matrices, integer contraction, self-conjugacy, residue-class parity.}
\hypersetup{pdfauthor={Maxim Antakov},pdftitle={A Residue-Class Energy-Parity Bound for the Nonexistence of Circulant Weighing Matrices}}
\begin{document}
\begin{abstract}
We derive a necessary condition for the existence of circulant weighing matrices by relating coefficient divisibility in integer contractions to the number of zero entries in their generating sequences. For contractions of odd multiplicity, parity and preservation of correlation energy give an explicit lower bound on the number of zeros. The bound applies to both even and odd matrix orders. Screening 2,622 open-labelled pairs in a local La Jolla repository snapshot ($n\leq1000$, $K\leq361$) yields 228 analytical exclusions using the combined tests, including 11 direct applications of the energy-parity bound. Seven of these are not excluded by the restricted classical baseline evaluated in the study. Explicit certificates are provided; priority relative to the wider literature is not claimed.
\end{abstract}
\maketitle
\section{Introduction}
A circulant weighing matrix $\CW(n,K)$ is an $n\times n$ circulant matrix $W$ with entries in $\{-1,0,1\}$ satisfying $WW^{\mathsf T}=KI_n$, where $K>0$ is its weight and $I_n$ is the identity matrix. Its generating sequence is a perfect ternary sequence, with zero periodic autocorrelation at every nonzero cyclic shift. Such sequences arise in combinatorial design, signal processing and coded imaging.

Despite numerous constructions and nonexistence results, many existence problems remain unresolved in the La Jolla Circulant Weighing Matrices Repository \cite{gordon}. Established approaches include numerical multipliers, self-conjugacy arguments, group-ring projections and reduction theorems \cite{agz,arasu,millar}. In particular, integer contraction preserves the defining autocorrelation identity and permits the derivation of necessary coefficient-divisibility conditions.

Here we combine these classical conditions with the parity of the number of zero entries in individual residue classes and the correlation energy of the contraction. This gives a lower bound on the total number of zeros in the generating sequence, applicable to both even and odd orders. The bound is particularly relevant when the weight is close to the order.

Section 2 recalls the necessary algebraic tools. Section 3 assembles the divisibility and reduction constraints, and Section 4 establishes the energy-parity bound. Sections 5 and 6 present the catalogue screening and comparison with an explicitly delimited classical baseline. Section 7 concludes.

\section{Mathematical preliminaries}
Let $P=(p_0,\ldots,p_{n-1})\in\{-1,0,1\}^n$. Its periodic autocorrelation is $R_P(s)=\sum_{i=0}^{n-1}p_ip_{i+s}$, with indices taken modulo $n$. The sequence generates a $\CW(n,K)$ precisely when
\begin{equation}\label{eq:acf}
R_P(s)=K\delta_{s,0}\qquad(0\leq s<n).
\end{equation}
Here $K$ counts the nonzero entries. Since $\sum_s R_P(s)=(\sum_i p_i)^2$, the weight is a square, $K=h^2$ for a positive integer $h$. Negating all entries if necessary, we assume $\sum_i p_i=h$. The numbers of positive, negative and zero entries are respectively $h(h+1)/2$, $h(h-1)/2$ and $n-K$.

For any positive integer $d$, write $\R_d=\Z[x]/(x^d-1)$ and define the involution $A^*(x)=A(x^{-1})$. Identifying a sequence with its coefficient polynomial, $P(x)=\sum_{i=0}^{n-1}p_ix^i$, condition \eqref{eq:acf} becomes
\begin{equation}\label{eq:poly}
PP^*=K\qquad\text{in }\R_n.
\end{equation}
All congruences modulo an integer in these rings are understood coefficientwise.

\begin{lemma}[Contraction identity; cf. \cite{agz}, Lemma 2.5]
\label{lem:contract}
Let $P$ generate a $\CW(n,K)$. For any divisor $d\mid n$, put $m=n/d$ and define the integer contraction $C$ of length $d$ by
\begin{equation}\label{eq:contract}
c_j=\sum_{i=0}^{m-1}p_{j+id},\qquad 0\leq j<d.
\end{equation}
Then $CC^*=K$ in $\R_d$ and
\begin{equation}\label{eq:energy}
|c_j|\leq m,\qquad \sum_j c_j=h,\qquad \sum_j c_j^2=K.
\end{equation}
\end{lemma}
\begin{proof}
Reduction modulo $x^d-1$ is a ring homomorphism $\R_n\to\R_d$ which commutes with the involution and maps $P$ to $C$. Applying it to \eqref{eq:poly} gives $CC^*=K$. The bound and sum identity follow from \eqref{eq:contract}; the energy identity follows by comparing constant coefficients of $CC^*=K$.
\end{proof}

The next lemma is the coprime-order case of classical self-conjugacy divisibility (cf. \cite{agz}, Theorem 2.2). We give a short proof to make the precise hypotheses explicit.

\begin{lemma}[Self-conjugacy divisibility]\label{lem:self}
Let $p$ be prime, $d>1$, $\gcd(p,d)=1$, and suppose $p^t\equiv-1\pmod d$ for some $t\geq1$. If $A\in\R_d$ satisfies $AA^*\equiv0\pmod{p^{2a}}$ for a positive integer $a$, then $A\equiv0\pmod{p^a}$.
\end{lemma}
\begin{proof}
Reduce coefficients modulo $p$, writing $\overline A$ for the resulting polynomial in $\mathbb F_p[x]/(x^d-1)$. By the Frobenius identity and the assumed congruence,
\[
\overline A^{p^t}=\overline A(x^{p^t})=\overline A(x^{-1})=\overline A^*.
\]
Hence $\overline A^{p^t+1}=0$, which implies $\overline A^{p^{t+1}}=\overline A(x^{p^{t+1}})=0$. Multiplication of exponents by $p^{t+1}$ permutes the residues modulo $d$, since $\gcd(p,d)=1$. Thus $\overline A=0$, so $A=pA_1$ with $A_1\in\R_d$. Substitution gives $A_1A_1^*\equiv0\pmod{p^{2(a-1)}}$. Repetition proves the assertion.
\end{proof}

\section{Divisibility constraints for integer contractions}
Write $h=\prod_{i=1}^{r}p_i^{a_i}$, where the $p_i$ are distinct primes. For each divisor $d>1$ of $n$, define
\begin{equation}\label{eq:D0}
D_0(d)=\prod_{\substack{i:\ p_i^t\equiv-1\pmod d\text{ for some }t\geq1}}p_i^{a_i},
\end{equation}
with the empty product equal to one.

\begin{proposition}[Combined divisibility]\label{prop:combined}
Every coefficient of the contraction of length $d$ is divisible by $D_0(d)$.
\end{proposition}
\begin{proof}
By Lemma \ref{lem:contract}, $CC^*=h^2$. For each prime included in \eqref{eq:D0}, the defining congruence implies coprimality with $d$, and Lemma \ref{lem:self} gives $p_i^{a_i}\mid c_j$. The prime powers are pairwise coprime, so their product divides every coefficient.
\end{proof}

When $d$ is even, Lemma \ref{lem:self} does not apply directly with $p=2$. The following auxiliary result is related to the group-ring divisibility methods discussed in \cite{millar}.

\begin{proposition}[Even-order contraction]\label{prop:even}
Let $d=2q\mid n$, where $q>1$ is odd. If $2^{2a}\mid K$ for $a\geq1$ and $2^t\equiv-1\pmod q$ for some $t\geq1$, then $2^{a-1}\mid c_j$ for every $j$.
\end{proposition}
\begin{proof}
Using $\Z_{2q}\cong\Z_q\times\Z_2$, represent the contraction as $C(x,y)=E(x)+yF(x)$, where $E,F\in\R_q$ and $y^2=1$. Evaluating $CC^*=K$ at $y=1$ and $y=-1$ gives
\[
(E+F)(E+F)^*=(E-F)(E-F)^*=K.
\]
By Lemma \ref{lem:self}, the coefficients of both $E+F$ and $E-F$ are divisible by $2^a$. Adding and subtracting these polynomials shows that the coefficients of $E$ and $F$ are divisible by $2^{a-1}$. These are exactly the coefficients of $C$ in the product-group representation.
\end{proof}

The two divisibility factors can be combined by taking their least common multiple. In what follows, $D$ denotes any positive integer rigorously established to divide every contraction coefficient. Necessarily $D^2\mid K$ by \eqref{eq:energy}.

\begin{proposition}[Magnitude and energy constraints]\label{prop:bounds}
Suppose a $\CW(n,K)$ exists, with $n=dm$, and $D\mid c_j$ for every $j$. Then
\begin{equation}\label{eq:bounds}
D\leq m,\qquad K\leq dD^2\left\lfloor\frac{m}{D}\right\rfloor^2.
\end{equation}
Moreover, if $D\leq m<2D$, a $\CW(d,K/D^2)$ must exist.
\end{proposition}
\begin{proof}
By \eqref{eq:energy}, each $|c_j|$ is at most $D\lfloor m/D\rfloor$. Squaring and summing gives the energy bound; $D>m$ would force zero energy. If $D\leq m<2D$, then $c_j/D\in\{-1,0,1\}$ and $(C/D)(C/D)^*=K/D^2$, establishing the reduction.
\end{proof}

These constraints are consequences of the classical contraction and divisibility framework and are closely related to established reduction methods \cite{arasu,millar}. We next use the same framework to bound the number of zeros in the original sequence rather than the magnitude of its contraction coefficients.

\section{The residue-class energy-parity obstruction}
For a contraction of length $d$ with multiplicity $m=n/d$, let $u_j,v_j,z_j$ count the positive, negative and zero entries in the residue class $j$ modulo $d$. Since $u_j+v_j+z_j=m$ and $c_j=u_j-v_j$, we have
\begin{equation}\label{eq:parity}
z_j\equiv m-c_j\pmod 2.
\end{equation}
This elementary identity links contraction coefficients to the support of the original generating sequence.

\begin{theorem}[Residue-class energy-parity bound]\label{thm:main}
Suppose a $\CW(n,K)$ exists, where $n=dm$ and $m$ is odd. If every coefficient of the contraction of length $d$ is divisible by a positive integer $D$, then
\begin{equation}\label{eq:main}
\boxed{\displaystyle n-K\geq
\begin{cases}
d, & D\text{ even},\\[3pt]
\max\{0,d-\lfloor K/D^2\rfloor\}, & D\text{ odd}.
\end{cases}}
\end{equation}
\end{theorem}
\begin{proof}
By \eqref{eq:parity}, each even coefficient requires at least one zero in its residue class because $m$ is odd. If $N_o$ is the number of odd contraction coefficients, the residue classes are disjoint and therefore
\begin{equation}\label{eq:zero}
n-K=\sum_{j=0}^{d-1}z_j\geq d-N_o.
\end{equation}
If $D$ is even, $N_o=0$, giving the first bound. Otherwise every odd coefficient has magnitude at least $D$. By Lemma \ref{lem:contract},
\[
N_oD^2\leq \sum_j c_j^2=K.
\]
Consequently $N_o\leq\lfloor K/D^2\rfloor$. Substitution in \eqref{eq:zero}, together with $n-K\geq0$, proves the second bound.
\end{proof}

Violation of either bound in \eqref{eq:main} establishes nonexistence. The following special case illustrates the use of the even-order divisibility constraint.

\begin{corollary}[High-weight obstruction for even orders]\label{cor:even}
Let $n=2qm$ with $q>1$ and $m$ odd, $q$ odd, and suppose $16\mid K$ and $2^t\equiv-1\pmod q$ for some $t\geq1$. If a $\CW(n,K)$ exists, then
\begin{equation}\label{eq:special}
K\leq n-2q.
\end{equation}
\end{corollary}
\begin{proof}
Proposition \ref{prop:even} with $a=2$ establishes evenness of the coefficients of the contraction of length $2q$. Apply Theorem \ref{thm:main} with $d=2q$ and $D=2$.
\end{proof}

The parity identity \eqref{eq:parity} also holds for even $m$. In that case, even contraction coefficients impose even numbers of zeros in their residue classes, but this alone does not force a positive number of zeros. For odd $m$, Theorem \ref{thm:main} applies irrespective of the parity of $n$. Its bound is a necessary, not sufficient, condition for existence, and a violation for any admissible contraction suffices to exclude the original parameter pair. No assumption of properness is required.

\section{Catalogue screening}
\subsection{Data and procedure}
The input is the locally imported La Jolla repository snapshot v2.0, dated 12 November 2026 according to the recorded release metadata \cite{gordon}. It contains 15,538 parameter pairs with $n\leq1000$ and $K\leq361$, of which 2,622 are labelled \texttt{Open} (1,617 even and 1,005 odd orders). The remaining catalogue labels are \texttt{All} (521), \texttt{Yes} (271) and \texttt{No} (12,124). We retain these labels without interpreting \texttt{Open} as a guarantee that the problem has not been solved elsewhere. The catalogue key uses $\CW(n,h)$ with $h=\sqrt K$; all pairs in this paper use the weight convention $\CW(n,K)$.

For each open pair, every divisor $d>1$ of $n$ was examined. The prime factorisation of $h$ and modular exponentiation give the divisibility factors of Propositions \ref{prop:combined} and \ref{prop:even}. Their product (or least common multiple) gives a certified divisor $D$. Only nontrivial divisors $D>1$ were used for screening. All applicable tests were evaluated, rather than stopping at the first contradiction. The tests are summarised in Table \ref{tab:tests}. The reduction test uses only independently established nonexistence results or smaller reductions without the energy-parity bound.

\begin{table}[ht]
\caption{Analytical tests used in the screen.}\label{tab:tests}
\centering\small
\begin{tabular}{@{}cll@{}}
\toprule
Test & Obstruction & Condition for exclusion \\
\midrule
C1 & Magnitude & $D>m$ \\
C2 & Energy & $D\leq m$, $K>dD^2\lfloor m/D\rfloor^2$ \\
C3 & Reduction & $D\leq m<2D$, no $\CW(d,K/D^2)$ \\
C4 & Even-divisor parity & $m$ odd, $D$ even, $n-K<d$ \\
C5 & Odd-divisor energy-parity & $m$ odd, $D$ odd, $n-K<d-\lfloor K/D^2\rfloor$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Illustrative applications}
\begin{corollary}\label{cor:examples}
There exist no circulant weighing matrices $\CW(154,144)$, $\CW(155,144)$ or $\CW(187,144)$.
\end{corollary}
\begin{proof}
For $(154,144)$, take $d=22$, $m=7$. Since $16\mid144$ and $2^5\equiv-1\pmod{11}$, Proposition \ref{prop:even} gives $D=2$. Theorem \ref{thm:main} requires at least 22 zeros, whereas only 10 are available.

For $(155,144)$, take $d=31$, $m=5$. Since $3^{15}\equiv-1\pmod{31}$ and $9\mid144$, Lemma \ref{lem:self} gives $D=3$. Theorem \ref{thm:main} requires at least $31-144/9=15$ zeros, whereas only 11 are available.

For $(187,144)$, take $d=17$, $m=11$. The congruences $2^4\equiv3^8\equiv-1\pmod{17}$ give $D=4\cdot3=12$ by Proposition \ref{prop:combined}. Since $12>11$, Proposition \ref{prop:bounds} excludes the matrix.
\end{proof}

\subsection{Screening results}
The five tests exclude 228 distinct open-labelled pairs (71 even and 157 odd orders), or 8.70\% of the 2,622 input pairs. The remaining 2,394 are not excluded by these tests; this does not establish their existence or current open status. There were no incomplete evaluations in this screen. Table \ref{tab:counts} reports overlapping criterion counts, and Table \ref{tab:weights} gives the nonzero exclusion counts by weight. The main theorem (C4 or C5) excludes 11 pairs, five of even order and six of odd order. All exclusions are analytical: computation is used to find and check the certificates, not to enumerate candidate ternary sequences.

\begin{table}[ht]
\caption{Effectiveness of the analytical tests. ``Only'' means not excluded by another C1--C5 test. Applicability follows the implementation (for C1 it coincides with rejection). The last column is a disjoint allocation beyond the evaluated baseline, as described in Section \ref{sec:comparison}.}\label{tab:counts}
\centering\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Test & Applicable & Excluded & Only & Beyond baseline \\
\midrule
C1 & 113 & 113 & 105 & 32 \\
C2 & 2358 & 0 & 0 & 0 \\
C3 & 637 & 114 & 106 & 0 \\
C4 & 803 & 5 & 3 & 3 \\
C5 & 1235 & 6 & 4 & 4 \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\caption{Results for weights with at least one exclusion. The other eight weights account for 774 open pairs and no exclusions.}\label{tab:weights}
\centering\small
\begin{tabular}{@{}rrrrr@{}}
\toprule
$K$ & Open pairs & C1--C5 union & C4--C5 union & Not excluded \\
\midrule
36 & 375 & 49 & 0 & 326 \\
100 & 324 & 19 & 0 & 305 \\
144 & 305 & 61 & 4 & 244 \\
196 & 317 & 25 & 2 & 292 \\
225 & 274 & 50 & 3 & 224 \\
324 & 253 & 24 & 2 & 229 \\
\midrule
All weights & 2622 & 228 & 11 & 2394 \\
\bottomrule
\end{tabular}
\end{table}

The screening run records no false exclusions among 793 known parameter pairs. The 250 stored certificates for the 228 exclusions were also checked in a separate exact-arithmetic implementation, including the smaller-order contradictions used in C3. Appendix \ref{app:certs} records one preferred certificate per excluded pair. The original catalogue and the full validation population are not reproduced in the supplied reports, so the catalogue census and known-pair validation are reported from the screening run, not as an independent re-import of the source data.

\section{Comparison with established criteria}\label{sec:comparison}
\subsection{Reference baseline}
To distinguish the effect of the support bound from that of earlier algebraic methods, the screening report defines a restricted classical baseline: single-prime self-conjugacy and contractions, Arasu's reduction theorem and explicit cases \cite{arasu}, the explicit results in \cite{agz,nabavi}, Millar's Table 3.1 \cite{millar}, and the established spectra of weights 4, 9 and 16 \cite{hollon,arasuma,ang,weight16}. Single-prime reductions are also tested against these obstructions. The baseline deliberately excludes products of distinct prime-power divisors and the energy-parity theorem. Millar's Theorems 3.2.7--3.2.9 were not fully implemented, so it is not an exhaustive representation of the literature.

Reconciliation of the baseline and screening records gives 261 baseline exclusions over the full input, of which 189 overlap the 228 exclusions from C1--C5. Thus 72 are baseline-only and 39 are screen-only, for a reported union of 300. Within the 228 screened exclusions, 32 further pairs are excluded by combined divisibility before using the parity bound, and seven further pairs are excluded by the parity bound. This disjoint accounting is relative to the implemented baseline, not a count of new theorems or previously unsolved problems.

\subsection{Additional energy-parity exclusions}
Table \ref{tab:parity} contains all 11 applications of Theorem \ref{thm:main}. The seven marked by an asterisk are the pairs for which neither the evaluated baseline nor the earlier screening tests yielded an exclusion. The displayed congruences, together with Lemma \ref{lem:self} or Proposition \ref{prop:even}, give explicit proofs independent of any search for sequences. The four unmarked pairs are also excluded by the evaluated baseline.

\begin{table}[ht]
\caption{All energy-parity exclusions. $z=n-K$ and $L$ is the lower bound in Theorem \ref{thm:main}. An asterisk indicates an additional exclusion relative to the evaluated baseline.}\label{tab:parity}
\centering\small
\begin{tabular}{@{}rrrrrrrl@{}}
\toprule
$n$ & $K$ & $d$ & $m$ & $D$ & $z$ & $L$ & Witness \\
\midrule
$154^*$ &144&22&7&2&10&22&$2^5\equiv-1\ (11)$\\
$155^*$ &144&31&5&3&11&15&$3^{15}\equiv-1\ (31)$\\
165 &144&33&5&4&21&33&$2^5\equiv-1\ (33)$\\
170 &144&34&5&6&26&34&$2^4\ (17),\ 3^8\ (34)$\\
$198^*$ &196&22&9&7&2&18&$7^5\equiv-1\ (22)$\\
$203^*$ &196&29&7&2&7&29&$2^{14}\equiv-1\ (29)$\\
$231^*$ &225&21&11&5&6&12&$5^3\equiv-1\ (21)$\\
$234^*$ &225&26&9&5&9&17&$5^2\equiv-1\ (26)$\\
238 &225&34&7&15&13&33&$3^8\ (34),\ 5^8\ (34)$\\
$327^*$ &324&109&3&2&3&109&$2^{18}\equiv-1\ (109)$\\
341 &324&31&11&9&17&27&$3^{15}\equiv-1\ (31)$\\
\bottomrule
\end{tabular}
\par\smallskip\footnotesize Each witness $p^t\ (q)$ means $p^t\equiv-1\pmod q$. For the power of two at $d=22,34$, use Proposition \ref{prop:even}.
\end{table}

The literature review supplied with the screen identifies 189 of the 228 exclusions as implied by evaluated published results and leaves priority unresolved for the other 39. Neither the catalogue label nor failure of the restricted baseline is evidence of priority. In particular, recently announced computational work on the repository \cite{gsi} has not been exhaustively cross-checked against these pairs. Accordingly, the seven additional energy-parity applications are presented as explicit analytical exclusions, without claiming that they were previously unresolved in the literature.

\subsection{Scope and limitations}
The observed effect of the main theorem is concentrated at high density $K/n$. Table \ref{tab:density} shows the number of open pairs admitting an applicable contraction ($m$ odd and $D>1$), and the number excluded. No exclusions by C4--C5 occur at density at most 0.75, and nine of the eleven occur above 0.90. The denominators in the last two bins are small; these observations describe the sampled catalogue rather than a statistical prediction for other orders or weights.

\begin{table}[ht]
\caption{Energy-parity exclusions by weight density.}\label{tab:density}
\centering\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Density $K/n$ & Open & Applicable & Excluded & Beyond baseline \\
\midrule
$\leq0.50$ &2222&1519&0&0\\
$(0.50,0.75]$ &275&189&0&0\\
$(0.75,0.90]$ &88&57&2&0\\
$(0.90,0.95]$ &21&12&3&2\\
$(0.95,1.00]$ &16&14&6&5\\
\midrule
Total &2622&1791&11&7\\
\bottomrule
\end{tabular}
\end{table}

The bound relies on odd contraction multiplicity and an established divisibility factor; it is not a general classification of CW matrices. No conclusion about existence follows when all tests pass. Further nonexistence criteria, more general group-ring divisibility results, and a broader priority review may change the comparison counts, but do not affect the validity of the explicit energy-parity certificates.

\section{Conclusions}
By combining classical integer contraction and self-conjugacy with residue-class parity, we obtain a lower bound on the number of zero entries of the generating sequence of a circulant weighing matrix. Unlike a magnitude obstruction, the bound can yield a contradiction when the contraction coefficients still admit nonzero values. The criterion applies to even and odd orders and requires no hypothesis of properness.

In the recorded La Jolla v2.0 snapshot, the combined analytical screen excludes 228 of 2,622 open-labelled parameter pairs. Eleven are excluded directly by the energy-parity theorem, seven beyond the restricted comparison baseline. These certificates illustrate the utility of support constraints for high-weight matrices. A comprehensive comparison with earlier results and recent computational reports remains necessary before any claim of priority for the individual pairs can be made.

\subsection*{Acknowledgements}
The author acknowledges the use of artificial intelligence tools, including OpenAI's ChatGPT and an AI-assisted coding agent, in the preparation of this work. These tools assisted in exploring possible mathematical approaches, developing and checking proofs, drafting and refining the manuscript, identifying relevant literature, implementing computational procedures, and numerically verifying the reported statistical results and nonexistence certificates.

The overall research direction was determined by the author. The author has personally checked all statements and every step of the mathematical proofs presented in this article and assumes full responsibility for the content, correctness, and conclusions of the work.

\clearpage
\appendix
\section{Nonexistence certificates}\label{app:certs}
The following table gives one independently checked certificate for each of the 228 exclusions by C1--C5. For compactness, a witness $p^t(q)$ means $p^t\equiv-1\pmod q$. The exponent of each prime in $h=\sqrt K$ determines its divisibility factor. All witnesses are applied through Lemma \ref{lem:self}, except those with $p=2$ and $q=d/2$ in an even contraction, which use Proposition \ref{prop:even}. The column $D$ is the resulting coefficient divisor. Each inequality in C1, C4 and C5 contradicts the corresponding necessary condition. For C3 the displayed pair is the reduced matrix; the code W4, W9 or W16 denotes its exclusion by the known spectrum of that weight \cite{hollon,ang,weight16}. Code A denotes an application of Arasu's Theorem 4 \cite{arasu} to the reduced pair with the indicated prime and witness (or the displayed further reduction, using the same witness). Code M denotes a further magnitude obstruction, with its own contraction length, divisor and witnesses. All C3 rows satisfy $D\leq m<2D$. The table includes previously implied results as well as results with unresolved priority.

\begingroup
\small
\setlength{\tabcolsep}{3.8pt}
\renewcommand{\arraystretch}{1.05}
\begin{longtable}{@{}rrrrrlp{2.28in}@{}}
\caption{Preferred certificates, sorted by order and weight.}\label{tab:appendix}\\
\toprule
$n$ & $K$ & $d$ & $m$ & $D$ & Witness(es) & Obstruction \\
\midrule
\endfirsthead
\multicolumn{7}{@{}l}{\footnotesize Table \ref{tab:appendix} (continued)}\\
\toprule
$n$ & $K$ & $d$ & $m$ & $D$ & Witness(es) & Obstruction \\
\midrule
\endhead
\bottomrule
\multicolumn{7}{r@{}}{\footnotesize Continued on next page}\\
\endfoot
\bottomrule
\endlastfoot
154 & 144 & 22 & 7 & 2 & $2^{5}\ (11)$ & C4: $10<22$ \\
155 & 144 & 31 & 5 & 3 & $3^{15}\ (31)$ & C5: $11<15$ \\
165 & 144 & 33 & 5 & 4 & $2^{5}\ (33)$ & C4: $21<33$ \\
170 & 144 & 34 & 5 & 6 & $2^{4}\ (17),\ 3^{8}\ (34)$ & C1: $6>5$ \\
187 & 144 & 17 & 11 & 12 & $2^{4}\ (17),\ 3^{8}\ (17)$ & C1: $12>11$ \\
190 & 144 & 38 & 5 & 6 & $2^{9}\ (19),\ 3^{9}\ (38)$ & C1: $6>5$ \\
195 & 100 & 65 & 3 & 2 & $2^{6}\ (65)$ & C3: $(65,25)$; A: $5^{2}\ (13)$ \\
198 & 196 & 22 & 9 & 7 & $7^{5}\ (22)$ & C5: $2<18$ \\
203 & 144 & 29 & 7 & 12 & $2^{14}\ (29),\ 3^{14}\ (29)$ & C1: $12>7$ \\
203 & 196 & 29 & 7 & 2 & $2^{14}\ (29)$ & C4: $7<29$ \\
214 & 36 & 107 & 2 & 2 & $2^{53}\ (107)$ & C3: $(107,9)$; W9 \\
215 & 36 & 43 & 5 & 6 & $2^{7}\ (43),\ 3^{21}\ (43)$ & C1: $6>5$ \\
215 & 144 & 43 & 5 & 12 & $2^{7}\ (43),\ 3^{21}\ (43)$ & C1: $12>5$ \\
218 & 36 & 109 & 2 & 2 & $2^{18}\ (109)$ & C3: $(109,9)$; W9 \\
221 & 196 & 17 & 13 & 14 & $2^{4}\ (17),\ 7^{8}\ (17)$ & C1: $14>13$ \\
231 & 144 & 33 & 7 & 4 & $2^{5}\ (33)$ & C3: $(33,9)$; W9 \\
231 & 225 & 21 & 11 & 5 & $5^{3}\ (21)$ & C5: $6<12$ \\
234 & 225 & 26 & 9 & 5 & $5^{2}\ (26)$ & C5: $9<17$ \\
238 & 225 & 17 & 14 & 15 & $3^{8}\ (17),\ 5^{8}\ (17)$ & C1: $15>14$ \\
242 & 36 & 121 & 2 & 2 & $2^{55}\ (121)$ & C3: $(121,9)$; W9 \\
259 & 100 & 37 & 7 & 10 & $2^{18}\ (37),\ 5^{18}\ (37)$ & C1: $10>7$ \\
262 & 36 & 131 & 2 & 2 & $2^{65}\ (131)$ & C3: $(131,9)$; W9 \\
272 & 225 & 34 & 8 & 15 & $3^{8}\ (34),\ 5^{8}\ (34)$ & C1: $15>8$ \\
275 & 144 & 25 & 11 & 12 & $2^{10}\ (25),\ 3^{10}\ (25)$ & C1: $12>11$ \\
275 & 196 & 25 & 11 & 14 & $2^{10}\ (25),\ 7^{2}\ (25)$ & C1: $14>11$ \\
285 & 144 & 57 & 5 & 4 & $2^{9}\ (57)$ & C3: $(57,9)$; W9 \\
287 & 100 & 41 & 7 & 10 & $2^{10}\ (41),\ 5^{10}\ (41)$ & C1: $10>7$ \\
287 & 144 & 41 & 7 & 12 & $2^{10}\ (41),\ 3^{4}\ (41)$ & C1: $12>7$ \\
287 & 225 & 41 & 7 & 15 & $3^{4}\ (41),\ 5^{10}\ (41)$ & C1: $15>7$ \\
295 & 144 & 59 & 5 & 4 & $2^{29}\ (59)$ & C3: $(59,9)$; W9 \\
299 & 196 & 23 & 13 & 7 & $7^{11}\ (23)$ & C3: $(23,4)$; W4 \\
319 & 144 & 29 & 11 & 12 & $2^{14}\ (29),\ 3^{14}\ (29)$ & C1: $12>11$ \\
319 & 225 & 29 & 11 & 15 & $3^{14}\ (29),\ 5^{7}\ (29)$ & C1: $15>11$ \\
327 & 36 & 109 & 3 & 2 & $2^{18}\ (109)$ & C3: $(109,9)$; W9 \\
327 & 324 & 109 & 3 & 2 & $2^{18}\ (109)$ & C4: $3<109$ \\
333 & 100 & 37 & 9 & 10 & $2^{18}\ (37),\ 5^{18}\ (37)$ & C1: $10>9$ \\
335 & 36 & 67 & 5 & 6 & $2^{33}\ (67),\ 3^{11}\ (67)$ & C1: $6>5$ \\
335 & 144 & 67 & 5 & 12 & $2^{33}\ (67),\ 3^{11}\ (67)$ & C1: $12>5$ \\
336 & 225 & 42 & 8 & 5 & $5^{3}\ (42)$ & C3: $(42,9)$; W9 \\
341 & 324 & 31 & 11 & 9 & $3^{15}\ (31)$ & C5: $17<27$ \\
354 & 36 & 177 & 2 & 2 & $2^{29}\ (177)$ & C3: $(177,9)$; W9 \\
358 & 36 & 179 & 2 & 2 & $2^{89}\ (179)$ & C3: $(179,9)$; W9 \\
362 & 36 & 181 & 2 & 2 & $2^{90}\ (181)$ & C3: $(181,9)$; W9 \\
368 & 225 & 46 & 8 & 5 & $5^{11}\ (46)$ & C3: $(46,9)$; W9 \\
369 & 100 & 41 & 9 & 10 & $2^{10}\ (41),\ 5^{10}\ (41)$ & C1: $10>9$ \\
370 & 36 & 185 & 2 & 2 & $2^{18}\ (185)$ & C3: $(185,9)$; W9 \\
371 & 100 & 53 & 7 & 10 & $2^{26}\ (53),\ 5^{26}\ (53)$ & C1: $10>7$ \\
371 & 144 & 53 & 7 & 12 & $2^{26}\ (53),\ 3^{26}\ (53)$ & C1: $12>7$ \\
371 & 225 & 53 & 7 & 15 & $3^{26}\ (53),\ 5^{26}\ (53)$ & C1: $15>7$ \\
374 & 225 & 34 & 11 & 15 & $3^{8}\ (34),\ 5^{8}\ (34)$ & C1: $15>11$ \\
377 & 225 & 29 & 13 & 15 & $3^{14}\ (29),\ 5^{7}\ (29)$ & C1: $15>13$ \\
380 & 144 & 76 & 5 & 3 & $3^{9}\ (76)$ & C3: $(76,16)$; W16 \\
395 & 36 & 79 & 5 & 3 & $3^{39}\ (79)$ & C3: $(79,4)$; W4 \\
395 & 144 & 79 & 5 & 3 & $3^{39}\ (79)$ & C3: $(79,16)$; W16 \\
403 & 324 & 31 & 13 & 9 & $3^{15}\ (31)$ & C3: $(31,4)$; W4 \\
407 & 144 & 37 & 11 & 12 & $2^{18}\ (37),\ 3^{9}\ (37)$ & C1: $12>11$ \\
407 & 225 & 37 & 11 & 15 & $3^{9}\ (37),\ 5^{18}\ (37)$ & C1: $15>11$ \\
407 & 324 & 37 & 11 & 18 & $2^{18}\ (37),\ 3^{9}\ (37)$ & C1: $18>11$ \\
408 & 225 & 34 & 12 & 15 & $3^{8}\ (34),\ 5^{8}\ (34)$ & C1: $15>12$ \\
410 & 36 & 205 & 2 & 2 & $2^{10}\ (205)$ & C3: $(205,9)$; W9 \\
413 & 144 & 59 & 7 & 4 & $2^{29}\ (59)$ & C3: $(59,9)$; W9 \\
415 & 144 & 83 & 5 & 4 & $2^{41}\ (83)$ & C3: $(83,9)$; W9 \\
418 & 36 & 209 & 2 & 2 & $2^{45}\ (209)$ & C3: $(209,9)$; W9 \\
430 & 144 & 86 & 5 & 6 & $2^{7}\ (43),\ 3^{21}\ (86)$ & C1: $6>5$ \\
442 & 225 & 34 & 13 & 15 & $3^{8}\ (34),\ 5^{8}\ (34)$ & C1: $15>13$ \\
445 & 36 & 89 & 5 & 3 & $3^{44}\ (89)$ & C3: $(89,4)$; W4 \\
445 & 144 & 89 & 5 & 3 & $3^{44}\ (89)$ & C3: $(89,16)$; W16 \\
451 & 144 & 41 & 11 & 12 & $2^{10}\ (41),\ 3^{4}\ (41)$ & C1: $12>11$ \\
451 & 196 & 41 & 11 & 14 & $2^{10}\ (41),\ 7^{20}\ (41)$ & C1: $14>11$ \\
451 & 225 & 41 & 11 & 15 & $3^{4}\ (41),\ 5^{10}\ (41)$ & C1: $15>11$ \\
451 & 324 & 41 & 11 & 18 & $2^{10}\ (41),\ 3^{4}\ (41)$ & C1: $18>11$ \\
454 & 36 & 227 & 2 & 2 & $2^{113}\ (227)$ & C3: $(227,9)$; W9 \\
458 & 36 & 229 & 2 & 2 & $2^{38}\ (229)$ & C3: $(229,9)$; W9 \\
464 & 225 & 58 & 8 & 15 & $3^{14}\ (58),\ 5^{7}\ (58)$ & C1: $15>8$ \\
465 & 324 & 31 & 15 & 9 & $3^{15}\ (31)$ & C3: $(31,4)$; W4 \\
473 & 225 & 43 & 11 & 15 & $3^{21}\ (43),\ 5^{21}\ (43)$ & C1: $15>11$ \\
476 & 225 & 34 & 14 & 15 & $3^{8}\ (34),\ 5^{8}\ (34)$ & C1: $15>14$ \\
477 & 100 & 53 & 9 & 10 & $2^{26}\ (53),\ 5^{26}\ (53)$ & C1: $10>9$ \\
477 & 196 & 53 & 9 & 14 & $2^{26}\ (53),\ 7^{13}\ (53)$ & C1: $14>9$ \\
485 & 36 & 97 & 5 & 6 & $2^{24}\ (97),\ 3^{24}\ (97)$ & C1: $6>5$ \\
485 & 144 & 97 & 5 & 12 & $2^{24}\ (97),\ 3^{24}\ (97)$ & C1: $12>5$ \\
492 & 225 & 41 & 12 & 15 & $3^{4}\ (41),\ 5^{10}\ (41)$ & C1: $15>12$ \\
493 & 324 & 29 & 17 & 18 & $2^{14}\ (29),\ 3^{14}\ (29)$ & C1: $18>17$ \\
495 & 144 & 99 & 5 & 4 & $2^{15}\ (99)$ & C3: $(99,9)$; W9 \\
498 & 36 & 249 & 2 & 2 & $2^{41}\ (249)$ & C3: $(249,9)$; W9 \\
502 & 36 & 251 & 2 & 2 & $2^{25}\ (251)$ & C3: $(251,9)$; W9 \\
511 & 100 & 73 & 7 & 5 & $5^{36}\ (73)$ & C3: $(73,4)$; W4 \\
511 & 225 & 73 & 7 & 15 & $3^{6}\ (73),\ 5^{36}\ (73)$ & C1: $15>7$ \\
515 & 36 & 103 & 5 & 3 & $3^{17}\ (103)$ & C3: $(103,4)$; W4 \\
515 & 144 & 103 & 5 & 3 & $3^{17}\ (103)$ & C3: $(103,16)$; W16 \\
527 & 324 & 31 & 17 & 9 & $3^{15}\ (31)$ & C3: $(31,4)$; W4 \\
535 & 144 & 107 & 5 & 4 & $2^{53}\ (107)$ & C3: $(107,9)$; W9 \\
543 & 36 & 181 & 3 & 2 & $2^{90}\ (181)$ & C3: $(181,9)$; W9 \\
549 & 196 & 61 & 9 & 14 & $2^{30}\ (61),\ 7^{30}\ (61)$ & C1: $14>9$ \\
554 & 36 & 277 & 2 & 2 & $2^{46}\ (277)$ & C3: $(277,9)$; W9 \\
555 & 36 & 185 & 3 & 2 & $2^{18}\ (185)$ & C3: $(185,9)$; W9 \\
555 & 100 & 185 & 3 & 2 & $2^{18}\ (185)$ & C3: $(185,25)$; A: $5^{18}\ (37)$ \\
555 & 324 & 185 & 3 & 2 & $2^{18}\ (185)$ & C3: $(185,81)$; M: $d\!=\!37,D\!=\!9$; $3^{9}\ (37)$ \\
559 & 196 & 43 & 13 & 14 & $2^{7}\ (43),\ 7^{3}\ (43)$ & C1: $14>13$ \\
559 & 225 & 43 & 13 & 15 & $3^{21}\ (43),\ 5^{21}\ (43)$ & C1: $15>13$ \\
559 & 324 & 43 & 13 & 18 & $2^{7}\ (43),\ 3^{21}\ (43)$ & C1: $18>13$ \\
574 & 225 & 41 & 14 & 15 & $3^{4}\ (41),\ 5^{10}\ (41)$ & C1: $15>14$ \\
581 & 144 & 83 & 7 & 4 & $2^{41}\ (83)$ & C3: $(83,9)$; W9 \\
583 & 144 & 53 & 11 & 12 & $2^{26}\ (53),\ 3^{26}\ (53)$ & C1: $12>11$ \\
583 & 225 & 53 & 11 & 15 & $3^{26}\ (53),\ 5^{26}\ (53)$ & C1: $15>11$ \\
583 & 324 & 53 & 11 & 18 & $2^{26}\ (53),\ 3^{26}\ (53)$ & C1: $18>11$ \\
584 & 144 & 146 & 4 & 3 & $3^{6}\ (146)$ & C3: $(146,16)$; W16 \\
585 & 196 & 65 & 9 & 14 & $2^{6}\ (65),\ 7^{6}\ (65)$ & C1: $14>9$ \\
592 & 225 & 148 & 4 & 3 & $3^{9}\ (148)$ & C3: $(148,25)$; M: $d\!=\!37,D\!=\!5$; $5^{18}\ (37)$ \\
594 & 36 & 297 & 2 & 2 & $2^{45}\ (297)$ & C3: $(297,9)$; W9 \\
605 & 144 & 121 & 5 & 4 & $2^{55}\ (121)$ & C3: $(121,9)$; W9 \\
610 & 36 & 305 & 2 & 2 & $2^{30}\ (305)$ & C3: $(305,9)$; W9 \\
615 & 36 & 205 & 3 & 2 & $2^{10}\ (205)$ & C3: $(205,9)$; W9 \\
615 & 100 & 205 & 3 & 2 & $2^{10}\ (205)$ & C3: $(205,25)$; A: $5^{10}\ (41)$ \\
615 & 196 & 205 & 3 & 2 & $2^{10}\ (205)$ & C3: $(205,49)$; M: $d\!=\!41,D\!=\!7$; $7^{20}\ (41)$ \\
615 & 324 & 205 & 3 & 2 & $2^{10}\ (205)$ & C3: $(205,81)$; M: $d\!=\!41,D\!=\!9$; $3^{4}\ (41)$ \\
623 & 100 & 89 & 7 & 5 & $5^{22}\ (89)$ & C3: $(89,4)$; W4 \\
623 & 225 & 89 & 7 & 15 & $3^{44}\ (89),\ 5^{22}\ (89)$ & C1: $15>7$ \\
626 & 36 & 313 & 2 & 2 & $2^{78}\ (313)$ & C3: $(313,9)$; W9 \\
629 & 324 & 37 & 17 & 18 & $2^{18}\ (37),\ 3^{9}\ (37)$ & C1: $18>17$ \\
635 & 36 & 127 & 5 & 3 & $3^{63}\ (127)$ & C3: $(127,4)$; W4 \\
635 & 144 & 127 & 5 & 3 & $3^{63}\ (127)$ & C3: $(127,16)$; W16 \\
636 & 225 & 53 & 12 & 15 & $3^{26}\ (53),\ 5^{26}\ (53)$ & C1: $15>12$ \\
638 & 225 & 58 & 11 & 15 & $3^{14}\ (58),\ 5^{7}\ (58)$ & C1: $15>11$ \\
639 & 196 & 71 & 9 & 7 & $7^{35}\ (71)$ & C3: $(71,4)$; W4 \\
642 & 36 & 321 & 2 & 2 & $2^{53}\ (321)$ & C3: $(321,9)$; W9 \\
645 & 144 & 129 & 5 & 4 & $2^{7}\ (129)$ & C3: $(129,9)$; W9 \\
645 & 324 & 43 & 15 & 18 & $2^{7}\ (43),\ 3^{21}\ (43)$ & C1: $18>15$ \\
654 & 144 & 218 & 3 & 2 & $2^{18}\ (109)$ & C3: $(218,36)$; A: $(109,9)$, W9 \\
655 & 144 & 131 & 5 & 4 & $2^{65}\ (131)$ & C3: $(131,9)$; W9 \\
656 & 225 & 82 & 8 & 15 & $3^{4}\ (82),\ 5^{10}\ (82)$ & C1: $15>8$ \\
657 & 100 & 73 & 9 & 5 & $5^{36}\ (73)$ & C3: $(73,4)$; W4 \\
657 & 196 & 73 & 9 & 7 & $7^{12}\ (73)$ & C3: $(73,4)$; W4 \\
665 & 144 & 133 & 5 & 3 & $3^{9}\ (133)$ & C3: $(133,16)$; W16 \\
670 & 144 & 134 & 5 & 6 & $2^{33}\ (67),\ 3^{11}\ (134)$ & C1: $6>5$ \\
671 & 144 & 61 & 11 & 12 & $2^{30}\ (61),\ 3^{5}\ (61)$ & C1: $12>11$ \\
671 & 196 & 61 & 11 & 14 & $2^{30}\ (61),\ 7^{30}\ (61)$ & C1: $14>11$ \\
671 & 225 & 61 & 11 & 15 & $3^{5}\ (61),\ 5^{15}\ (61)$ & C1: $15>11$ \\
671 & 324 & 61 & 11 & 18 & $2^{30}\ (61),\ 3^{5}\ (61)$ & C1: $18>11$ \\
679 & 100 & 97 & 7 & 10 & $2^{24}\ (97),\ 5^{48}\ (97)$ & C1: $10>7$ \\
679 & 144 & 97 & 7 & 12 & $2^{24}\ (97),\ 3^{24}\ (97)$ & C1: $12>7$ \\
679 & 225 & 97 & 7 & 15 & $3^{24}\ (97),\ 5^{48}\ (97)$ & C1: $15>7$ \\
687 & 36 & 229 & 3 & 2 & $2^{38}\ (229)$ & C3: $(229,9)$; W9 \\
688 & 225 & 172 & 4 & 3 & $3^{21}\ (172)$ & C3: $(172,25)$; M: $d\!=\!43,D\!=\!5$; $5^{21}\ (43)$ \\
693 & 144 & 99 & 7 & 4 & $2^{15}\ (99)$ & C3: $(99,9)$; W9 \\
694 & 36 & 347 & 2 & 2 & $2^{173}\ (347)$ & C3: $(347,9)$; W9 \\
695 & 36 & 139 & 5 & 6 & $2^{69}\ (139),\ 3^{69}\ (139)$ & C1: $6>5$ \\
695 & 144 & 139 & 5 & 12 & $2^{69}\ (139),\ 3^{69}\ (139)$ & C1: $12>5$ \\
697 & 324 & 41 & 17 & 18 & $2^{10}\ (41),\ 3^{4}\ (41)$ & C1: $18>17$ \\
707 & 144 & 101 & 7 & 12 & $2^{50}\ (101),\ 3^{50}\ (101)$ & C1: $12>7$ \\
711 & 196 & 79 & 9 & 7 & $7^{39}\ (79)$ & C3: $(79,4)$; W4 \\
712 & 144 & 178 & 4 & 3 & $3^{44}\ (178)$ & C3: $(178,16)$; W16 \\
715 & 196 & 65 & 11 & 14 & $2^{6}\ (65),\ 7^{6}\ (65)$ & C1: $14>11$ \\
726 & 36 & 363 & 2 & 2 & $2^{55}\ (363)$ & C3: $(363,9)$; W9 \\
731 & 324 & 43 & 17 & 18 & $2^{7}\ (43),\ 3^{21}\ (43)$ & C1: $18>17$ \\
737 & 225 & 67 & 11 & 15 & $3^{11}\ (67),\ 5^{11}\ (67)$ & C1: $15>11$ \\
742 & 225 & 53 & 14 & 15 & $3^{26}\ (53),\ 5^{26}\ (53)$ & C1: $15>14$ \\
749 & 144 & 107 & 7 & 4 & $2^{53}\ (107)$ & C3: $(107,9)$; W9 \\
752 & 225 & 94 & 8 & 5 & $5^{23}\ (94)$ & C3: $(94,9)$; W9 \\
754 & 225 & 58 & 13 & 15 & $3^{14}\ (58),\ 5^{7}\ (58)$ & C1: $15>13$ \\
755 & 36 & 151 & 5 & 3 & $3^{25}\ (151)$ & C3: $(151,4)$; W4 \\
755 & 144 & 151 & 5 & 3 & $3^{25}\ (151)$ & C3: $(151,16)$; W16 \\
763 & 144 & 109 & 7 & 4 & $2^{18}\ (109)$ & C3: $(109,9)$; W9 \\
786 & 36 & 393 & 2 & 2 & $2^{65}\ (393)$ & C3: $(393,9)$; W9 \\
790 & 144 & 158 & 5 & 3 & $3^{39}\ (158)$ & C3: $(158,16)$; W16 \\
791 & 100 & 113 & 7 & 10 & $2^{14}\ (113),\ 5^{56}\ (113)$ & C1: $10>7$ \\
791 & 144 & 113 & 7 & 12 & $2^{14}\ (113),\ 3^{56}\ (113)$ & C1: $12>7$ \\
791 & 225 & 113 & 7 & 15 & $3^{56}\ (113),\ 5^{56}\ (113)$ & C1: $15>7$ \\
793 & 225 & 61 & 13 & 15 & $3^{5}\ (61),\ 5^{15}\ (61)$ & C1: $15>13$ \\
795 & 100 & 265 & 3 & 2 & $2^{26}\ (265)$ & C3: $(265,25)$; A: $5^{26}\ (53)$ \\
795 & 196 & 265 & 3 & 2 & $2^{26}\ (265)$ & C3: $(265,49)$; M: $d\!=\!53,D\!=\!7$; $7^{13}\ (53)$ \\
801 & 100 & 89 & 9 & 5 & $5^{22}\ (89)$ & C3: $(89,4)$; W4 \\
801 & 196 & 89 & 9 & 7 & $7^{44}\ (89)$ & C3: $(89,4)$; W4 \\
803 & 196 & 73 & 11 & 7 & $7^{12}\ (73)$ & C3: $(73,4)$; W4 \\
803 & 225 & 73 & 11 & 15 & $3^{6}\ (73),\ 5^{36}\ (73)$ & C1: $15>11$ \\
803 & 324 & 73 & 11 & 9 & $3^{6}\ (73)$ & C3: $(73,4)$; W4 \\
814 & 225 & 74 & 11 & 15 & $3^{9}\ (74),\ 5^{18}\ (74)$ & C1: $15>11$ \\
815 & 36 & 163 & 5 & 6 & $2^{81}\ (163),\ 3^{81}\ (163)$ & C1: $6>5$ \\
815 & 144 & 163 & 5 & 12 & $2^{81}\ (163),\ 3^{81}\ (163)$ & C1: $12>5$ \\
831 & 36 & 277 & 3 & 2 & $2^{46}\ (277)$ & C3: $(277,9)$; W9 \\
838 & 36 & 419 & 2 & 2 & $2^{209}\ (419)$ & C3: $(419,9)$; W9 \\
842 & 36 & 421 & 2 & 2 & $2^{210}\ (421)$ & C3: $(421,9)$; W9 \\
847 & 144 & 121 & 7 & 4 & $2^{55}\ (121)$ & C3: $(121,9)$; W9 \\
848 & 225 & 106 & 8 & 15 & $3^{26}\ (106),\ 5^{26}\ (106)$ & C1: $15>8$ \\
855 & 144 & 171 & 5 & 4 & $2^{9}\ (171)$ & C3: $(171,9)$; W9 \\
860 & 144 & 172 & 5 & 3 & $3^{21}\ (172)$ & C3: $(172,16)$; W16 \\
866 & 36 & 433 & 2 & 2 & $2^{36}\ (433)$ & C3: $(433,9)$; W9 \\
869 & 324 & 79 & 11 & 9 & $3^{39}\ (79)$ & C3: $(79,4)$; W4 \\
871 & 196 & 67 & 13 & 14 & $2^{33}\ (67),\ 7^{33}\ (67)$ & C1: $14>13$ \\
871 & 225 & 67 & 13 & 15 & $3^{11}\ (67),\ 5^{11}\ (67)$ & C1: $15>13$ \\
871 & 324 & 67 & 13 & 18 & $2^{33}\ (67),\ 3^{11}\ (67)$ & C1: $18>13$ \\
873 & 100 & 97 & 9 & 10 & $2^{24}\ (97),\ 5^{48}\ (97)$ & C1: $10>9$ \\
873 & 196 & 97 & 9 & 14 & $2^{24}\ (97),\ 7^{48}\ (97)$ & C1: $14>9$ \\
876 & 225 & 73 & 12 & 15 & $3^{6}\ (73),\ 5^{36}\ (73)$ & C1: $15>12$ \\
885 & 144 & 177 & 5 & 4 & $2^{29}\ (177)$ & C3: $(177,9)$; W9 \\
886 & 36 & 443 & 2 & 2 & $2^{221}\ (443)$ & C3: $(443,9)$; W9 \\
888 & 225 & 74 & 12 & 15 & $3^{9}\ (74),\ 5^{18}\ (74)$ & C1: $15>12$ \\
890 & 144 & 178 & 5 & 3 & $3^{44}\ (178)$ & C3: $(178,16)$; W16 \\
895 & 144 & 179 & 5 & 4 & $2^{89}\ (179)$ & C3: $(179,9)$; W9 \\
901 & 324 & 53 & 17 & 18 & $2^{26}\ (53),\ 3^{26}\ (53)$ & C1: $18>17$ \\
902 & 225 & 82 & 11 & 15 & $3^{4}\ (82),\ 5^{10}\ (82)$ & C1: $15>11$ \\
909 & 196 & 101 & 9 & 14 & $2^{50}\ (101),\ 7^{50}\ (101)$ & C1: $14>9$ \\
915 & 36 & 305 & 3 & 2 & $2^{30}\ (305)$ & C3: $(305,9)$; W9 \\
915 & 324 & 305 & 3 & 2 & $2^{30}\ (305)$ & C3: $(305,81)$; M: $d\!=\!61,D\!=\!9$; $3^{5}\ (61)$ \\
917 & 144 & 131 & 7 & 4 & $2^{65}\ (131)$ & C3: $(131,9)$; W9 \\
923 & 196 & 71 & 13 & 7 & $7^{35}\ (71)$ & C3: $(71,4)$; W4 \\
934 & 36 & 467 & 2 & 2 & $2^{233}\ (467)$ & C3: $(467,9)$; W9 \\
939 & 36 & 313 & 3 & 2 & $2^{78}\ (313)$ & C3: $(313,9)$; W9 \\
946 & 36 & 473 & 2 & 2 & $2^{35}\ (473)$ & C3: $(473,9)$; W9 \\
946 & 225 & 86 & 11 & 15 & $3^{21}\ (86),\ 5^{21}\ (86)$ & C1: $15>11$ \\
949 & 196 & 73 & 13 & 7 & $7^{12}\ (73)$ & C3: $(73,4)$; W4 \\
949 & 225 & 73 & 13 & 15 & $3^{6}\ (73),\ 5^{36}\ (73)$ & C1: $15>13$ \\
949 & 324 & 73 & 13 & 9 & $3^{6}\ (73)$ & C3: $(73,4)$; W4 \\
959 & 100 & 137 & 7 & 10 & $2^{34}\ (137),\ 5^{68}\ (137)$ & C1: $10>7$ \\
959 & 144 & 137 & 7 & 12 & $2^{34}\ (137),\ 3^{68}\ (137)$ & C1: $12>7$ \\
959 & 225 & 137 & 7 & 15 & $3^{68}\ (137),\ 5^{68}\ (137)$ & C1: $15>7$ \\
965 & 36 & 193 & 5 & 6 & $2^{48}\ (193),\ 3^{8}\ (193)$ & C1: $6>5$ \\
965 & 144 & 193 & 5 & 12 & $2^{48}\ (193),\ 3^{8}\ (193)$ & C1: $12>5$ \\
970 & 144 & 194 & 5 & 6 & $2^{24}\ (97),\ 3^{24}\ (194)$ & C1: $6>5$ \\
975 & 100 & 325 & 3 & 2 & $2^{30}\ (325)$ & C3: $(325,25)$; A: $5^{2}\ (13)$ \\
976 & 225 & 244 & 4 & 3 & $3^{5}\ (244)$ & C3: $(244,25)$; M: $d\!=\!61,D\!=\!5$; $5^{15}\ (61)$ \\
979 & 196 & 89 & 11 & 7 & $7^{44}\ (89)$ & C3: $(89,4)$; W4 \\
979 & 225 & 89 & 11 & 15 & $3^{44}\ (89),\ 5^{22}\ (89)$ & C1: $15>11$ \\
979 & 324 & 89 & 11 & 9 & $3^{44}\ (89)$ & C3: $(89,4)$; W4 \\
982 & 36 & 491 & 2 & 2 & $2^{245}\ (491)$ & C3: $(491,9)$; W9 \\
984 & 225 & 82 & 12 & 15 & $3^{4}\ (82),\ 5^{10}\ (82)$ & C1: $15>12$ \\
995 & 36 & 199 & 5 & 3 & $3^{99}\ (199)$ & C3: $(199,4)$; W4 \\
995 & 144 & 199 & 5 & 3 & $3^{99}\ (199)$ & C3: $(199,16)$; W16 \\
\end{longtable}
\endgroup
\end{document}